\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Kazhdan--Lusztig support under matroid 2-sums},
  pdfauthor={Yiheng Fang}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\supp}{supp}
\newcommand{\pc}{\mathbin{\|}}
\newcommand{\two}{\mathbin{\oplus_2}}
\newcommand{\Zcal}{\mathcal Z}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\oddtop}{\tau}
\newcommand{\LL}{\mathcal L}
\newcommand{\Nzero}{\mathbb Z_{\geq 0}}
\newcommand{\tri}{\Delta}
\title{Kazhdan--Lusztig support under matroid 2-sums}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that every connected regular matroid of positive rank at most
eight has a Kazhdan--Lusztig polynomial with positive coefficients in
all degrees allowed by the degree bound. The same holds for trees of
$2$-sums of connected regular pieces of ranks at most six, allowing
rank seven at vertices of degree at most one. These results use a
finite computation. Our main tool is a polynomial of a pointed matroid
that multiplies under parallel connection. Its coordinates are graded
multiplicities for signed permutation groups, with the beta invariant
as the last coordinate. For connected matroids of equal positive rank
representable over a common field, we deduce full support for the
parallel connection and the $2$-sum when defined, with top coefficient
at least the product of the beta invariants. We also reduce the
non-degeneracy conjecture of Gedeon, Proudfoot and Young to an
odd-rank nonvanishing problem for simple $3$-connected regular matroids
with triangles attached at a subset of their elements.
\end{abstract}

\section{Introduction}

The Kazhdan--Lusztig polynomial $P_M(t)$ of a matroid $M$, introduced by
Elias, Proudfoot and Wakefield \cite{EPW}, satisfies $\deg P_M<r/2$
when $M$ has rank $r>0$. Gedeon, Proudfoot and Young
\cite[Conjecture~2.5]{GPY} conjectured that every connected regular matroid
of positive rank is \emph{non-degenerate}, that is,
\[
                 \deg P_M=\left\lfloor (r-1)/2\right\rfloor .
\]
We say that $M$ has \emph{full support} if $[t^j]P_M>0$ whenever
$0\le 2j<r$. We work throughout with finite loopless matroids.

Nonnegativity of the coefficients \cite{BHM} makes non-degeneracy a
question of strict positivity in a single degree. For connected
regular matroids, contraction relates this question in odd ranks to
all the allowed degrees in every rank. Our approach to the odd ranks
is to cut the matroid along a $2$-separation. The two sides can both
have even rank, in which case we attach a triangle to each side at
the element used for the $2$-sum.

For matroids $A,B$ pointed at $e$, write $A\pc B$ for their parallel
connection and $A\two B$ for its deletion of $e$. We use the latter
operation only when neither mark is a coloop. In a tree of $2$-sums
each vertex carries a matroid with distinct non-coloops assigned to
its incident edges. Each edge specifies a $2$-sum at its two marks.
All trees are finite and nonempty. Recall that a matroid is regular
if it is representable over every field.

\begin{mainthm}[Computer-assisted]\label{thm:reg}
Every connected regular matroid of positive rank at most eight has full
support. So does every tree of $2$-sums of connected regular matroids of
ranks one through six, with pieces of rank seven also allowed at vertices
of degree at most one.
\end{mainthm}

In particular the total rank in the second assertion is unbounded.
A separate result gives a quantitative bound without regularity. Write
$\chi_M$ for the characteristic polynomial and
$\beta(M)=(-1)^{r-1}\chi'_M(1)$ for the beta invariant in positive rank.

\begin{mainthm}\label{thm:equal}
Let $A$ and $B$ be connected pointed matroids of the same rank $r>0$,
representable over a common field. For $K=A\pc B$ and also for
$K=A\two B$ when defined, $K$ has full support and
\[
                        [t^{r-1}]P_K\ge\beta(A)\beta(B)>0.
\]
\end{mainthm}

The factors in Theorem~\ref{thm:equal} can themselves be degenerate.
For instance, two copies of the Fano matroid attain the lower bound
for both operations (Example~\ref{ex:fano}). The key is to retain
more information at the common element than is recorded by the
ordinary polynomial. We express the normalized polynomial of a parallel
connection as a scalar product. The last coordinates give the beta
bound when the ranks agree. The first two coordinates give the
odd-rank bounds needed at the edges of a tree.

Put $p_M(s)=s^{r-1}P_M(s^{-2})$ for $r=r(M)>0$.
Let $\tri$ denote a three-element circuit. For a list $S$ of elements of
$M$ let $M[S]$ be obtained by parallel connection with a fresh copy of
$\tri$ at each entry, retaining the attachment elements. We use $M[e]$
for a single attachment. Define
\[
 \oddtop(M)=p_M(0)=
 \begin{cases}
 [t^{(r-1)/2}]P_M(t)&\text{if $r$ is odd},\\
 0&\text{if $r$ is even}
 \end{cases}
 \qquad (r>0).
\]
A connected matroid with at least four elements is $3$-connected if no
partition into two parts of size at least two has rank sum $r+1$.

\begin{mainthm}\label{thm:reduction}
The following assertions are equivalent.
\begin{enumerate}
\item Every connected regular matroid of positive rank is non-degenerate.
\item Every connected regular matroid of positive rank has full support.
\item For every simple $3$-connected regular matroid $N$ and every subset
$S\subseteq E(N)$ with $r(N)+|S|$ odd, one has $\oddtop(N[S])>0$.
\end{enumerate}
\end{mainthm}

Theorem~\ref{thm:reduction} leaves the unrestricted conjecture open.
The finite calculation covers all the subsets in its third assertion
through rank six of $N$, as well as the empty subset in rank seven.
It counts labeled subsets on each representative. For example, the
cycle matroid of $K_7$ has rank six and $21$ elements, so attaching
triangles at all its elements gives a test in rank $27$.

Section~\ref{sec:pre} collects the facts about pointed contractions
and equivariant polynomials that we use. We construct the scalar
product in Section~\ref{sec:prod}, prove positivity of its coordinates
in Section~\ref{sec:sign}, and prove Theorem~\ref{thm:equal} in
Section~\ref{sec:delete}. Sections~\ref{sec:tree} and~\ref{sec:subsets}
give the tree bound and the proof of Theorem~\ref{thm:reduction}.
Neither of these two theorems requires an exhaustive calculation.
Section~\ref{sec:finite} proves Theorem~\ref{thm:reg}, with details
of the computation in Appendix~\ref{app:implementation}.
Section~\ref{sec:open} describes the remaining cases.

\section{Contractions, connections and polynomial recursions}\label{sec:pre}

\subsection{Connected contractions}

Write $E=E(M)$ for the ground set of a matroid $M$, $r(X)$ for the
rank of $X\subseteq E$, and $r=r(E)$. In a representation, $r(X)$
is the dimension of the span of the columns in $X$ and $\cl(X)$ is
the set of all columns in this span. The closed sets form the lattice
of flats $\LL(M)$. A point is a rank-one flat. Simplification chooses
one representative of each point, preserving the ranked lattice.
A matroid is simple if every point is a singleton.
For a flat $F$, contraction $M/F$ quotients by the span of $F$ and
discards its elements. In particular, contraction by a flat preserves
regularity. Throughout, $M/e$ contracts the whole point of $e$,
whereas $M\setminus e$ deletes just $e$.

A basis is a minimal spanning set, a coloop is an element belonging
to every basis, and a circuit is a minimal dependent set.
A matroid is connected if no partition into two nonempty parts has
additive ranks. Such a partition, called a direct sum decomposition,
is equivalent to a partition crossed by no circuit. Indeed, if no circuit
crosses, bases of the two parts unite to a basis. The converse follows
from additivity. In particular parallel classes cannot split across a
direct sum, so simplification preserves connectedness.

\begin{lemma}\label{lem:contract}
If $M$ is connected and representable of rank at least two, then for any
$e\in E$ there is a point $F$ avoiding $e$ such that $M/F$ is connected.
\end{lemma}
\begin{proof}
Simplify, keeping $e$, and take a basis containing $e$. In the fundamental
bipartite graph join each nonbasis element to the basis elements on which
it has nonzero coordinates. Graph components span a direct sum. Conversely,
in a direct sum the basis splits into bases of the parts, and every edge
stays within a part. Thus the graph is connected. Every nonbasis vertex
has degree at least two by simplicity.

Suppose every basis vertex other than $e$ is a cut vertex. Among all
such vertices $b$ choose one for which a component $D$ of the graph
minus $b$ missing $e$ has minimum size. The degree condition gives a
basis vertex $c$ in $D$. Upon removal of $c$, the vertex $b$ and every
vertex outside $D$ remain connected to $e$. Since $c$ is a cut vertex,
a component missing $e$ lies strictly inside $D$, a contradiction.
Projecting along a non-cut basis vertex other than $e$ now removes
just that vertex and its edges. The new graph is connected. Contracting
the corresponding point before simplification restores only parallel
copies of surviving columns.
\end{proof}

\subsection{Parallel connections and their flats}

Let $A$ and $B$ be pointed matroids represented over one field. Use the
same name $e$ for their marks and otherwise disjoint ground sets. In the
direct sum of their ambient spans, quotient by the difference of the
marked vectors and keep one copy of $e$. The two spans now meet in
precisely the line of $e$. This represents $K=A\pc B$. For $X\subseteq
E(K)$ write $X_A=X\cap E(A)$ and similarly for $B$. Then
\begin{equation}\label{eq:rank}
 r_K(X)=r_A(X_A)+r_B(X_B)-
 \ind_{\{e\in\cl_A(X_A),\ e\in\cl_B(X_B)\}}.
\end{equation}
This field-independent formula proves preservation of regularity. It
also gives $r(K)=r(A)+r(B)-1$. If neither mark is a coloop, deleting
$e$ leaves this rank unchanged.

\begin{lemma}\label{lem:flat}
The flats of $K$ avoiding $e$ are exactly the unions $F_A\cup F_B$ of
flats avoiding the marks on the two sides. Their ranks add, and
\[
 K/(F_A\cup F_B)=(A/F_A)\pc(B/F_B),\qquad
 K/e=(A/e)\oplus(B/e).
\]
\end{lemma}
\begin{proof}
A flat restricts to a flat on each side. Conversely the two chosen
spans avoiding the line sum directly, and their sum meets either side
in just the chosen span there. Thus the union is closed and avoids
$e$. Quotienting by these spans still identifies the two images of
the marked line. Quotienting by the line itself separates the two sides.
\end{proof}

\begin{lemma}\label{lem:connected}
Parallel connection and, when defined, $2$-sum preserve connectedness.
\end{lemma}
\begin{proof}
In a direct partition of a parallel connection, connectedness on each
side forces that side into the part containing $e$. For a $2$-sum all
circuits avoiding $e$ on either side persist. For circuits $C_A,C_B$
through $e$, the set $(C_A\cup C_B)\setminus\{e\}$ is also a circuit.
Indeed each remainder is independent and minimally spans the common
line, so dependence of the union disappears on removing any element.
Fix one circuit through $e$ on each side, possible since the marks
are non-coloops. Pairing every circuit through $e$ on one side with
the fixed circuit on the other forces all their remainders into the
same part of any direct partition. Assigning $e$ to that part on both
sides would then leave no circuit crossing on either side. Connectedness
forces the other part to be empty.
\end{proof}

\subsection{Kazhdan--Lusztig polynomials and traces}

Write $r=r(M)$ and denote restriction to $F$ by $M|F$.
Let $\mu(F)=\mu(\varnothing,F)$ be the M\"obius function determined by
$\sum_{G\le F}\mu(G)=\ind_{F=\varnothing}$. Then
$\chi_M(t)=\sum_F\mu(F)t^{r-r(F)}$. The polynomial $P_M$ is characterized by the
degree bound, the value $1$ in rank zero, and the recursion
of Elias, Proudfoot and Wakefield \cite{EPW}
(see also \cite[Theorem~2.1]{GPY})
\begin{equation}\label{eq:kl}
 t^r P_M(t^{-1})=\sum_{F\in\LL(M)}\chi_{M|F}(t)P_{M/F}(t).
\end{equation}

For a finite group acting on a matroid $M$, let $P_M^g$ be the graded
trace of $g$ on its equivariant Kazhdan--Lusztig coefficients
\cite{GPYe}. We use two results of Braden, Huh, Matherne, Proudfoot
and Wang \cite[Theorems~1.3(1), 1.4 and Appendix~A]{BHM}.
These coefficients are genuine representations over $\mathbb C$ after
extension of scalars, with dimensions the ordinary coefficients, and
\begin{equation}\label{eq:mono}
        P_M\ge P_{M/F}\qquad(F\in\LL(M))
\end{equation}
coefficientwise. Here and below a coefficientwise inequality means
that the difference has nonnegative coefficients. For the empty flat
\eqref{eq:mono} is equality.

The trace $P_M^g$ has the same degree bound and rank-zero value as
$P_M$. We use the symmetry of the $Z$-polynomial
\cite[Proposition~2.3]{PXY} in its equivariant form
\cite[Corollary~4.5]{Pro} (see also \cite[Appendix~A]{BHM}).
Explicitly,
\begin{equation}\label{eq:z}
 Z_M^g(t)=\sum_{\substack{F\in\LL(M)\\gF=F}}
      t^{r(F)}P_{M/F}^g(t)=t^r Z_M^g(t^{-1}).
\end{equation}
In the orbit sum defining the equivariant polynomial, each induced
summand for a flat orbit contributes one trace per fixed coset, equivalently
per fixed flat. Superscripts are omitted at the identity.

In positive rank the other terms in \eqref{eq:z} uniquely determine
the empty-flat term. Indeed, the difference between two candidates
would be symmetric about $r/2$ and supported strictly below $r/2$.
Induction shows that the trace depends only on the ranked lattice and
the induced action. It also shows that $P_M^g$ multiplies on direct sums
with each summand stable under $g$. The candidate product satisfies the
degree bound, and the sum over fixed flats factors by induction on the
nonempty terms. Finally $[t^r]Z_M^g=1$ from the whole flat, so
$P_M^g(0)=1$. Simplification preserves the lattice and therefore the
ordinary polynomial.

A consequence of Lemma~\ref{lem:contract} and \eqref{eq:mono}
will be used repeatedly. If $0\le 2j<r$ and $M$ is connected and
representable, we can contract points successively to obtain a connected
matroid $M'$ of rank $2j+1$, preserving a prescribed element throughout.
Then
\begin{equation}\label{eq:rankdrop}
             [t^j]P_M\ \ge\ [t^j]P_{M'}=\oddtop(M').
\end{equation}
In particular it suffices to establish odd-rank top positivity in
any class closed under these connected contractions.

\section{The pointed polynomial}\label{sec:prod}

For a pointed matroid $(M,e)$ we seek coordinates that separate
the contributions of the two sides of a parallel connection. We
suppress $e$ from subscripts when the mark is understood. The
normalization $p_M=s^{r(M)-1}P_M(s^{-2})$ is adapted to the identity
\[
 r(A\pc B)-1=(r(A)-1)+(r(B)-1).
\]
The following theorem summarizes the identities we will prove in
this and the next two sections.

\begin{theorem}[Gluing identities]\label{thm:glue}
For each pointed representable $M$ of rank $d+1$ there are polynomials
$f_{M,i}\in\Nzero[s]$, zero for $i>d$, such that
\begin{align}
 f_{M,0}&=p_M,\qquad f_{M,d}=\beta(M),\label{eq:ends}\\
 p_{A\pc B}&=\sum_{i\ge0}f_{A,i}f_{B,i}\label{eq:inner}
\end{align}
for inputs over a common field. The last coordinate is positive for
connected $M$. Moreover,
\begin{equation}\label{eq:flip}
                 p_{M[e]}=s p_M+f_{M,1},
\end{equation}
where the terms on the right are the normalized contributions of the
$+1$ and $-1$ eigenspaces for the transposition of the two new elements,
respectively. Whenever the $2$-sum is defined,
\begin{equation}\label{eq:compare}
                  P_{A\two B}\ge P_{A\pc B}
\end{equation}
coefficientwise.
\end{theorem}

The recursion below uses the flats avoiding $e$. The missing flats
are exactly the interval above the point of $e$, and their contribution
is encoded by prescribing a value of the auxiliary variable $x$.
This prescription has two useful features. It respects multiplication
under parallel connection, and it allows us to recover $p_M$ by a
linear functional in $x$.

\subsection{The recursion at a mark}

Set $u=s+s^{-1}$ and let the bar send $s$ to $s^{-1}$, fixing $x$ and
the scalars. Put
\[
 \Zcal_M^g=s^r Z_M^g(s^{-2}),\qquad
 p_M^g=s^{r-1}P_M^g(s^{-2})\quad(r>0),
\]
where the rank restriction applies only to $p_M^g$. Thus
$\overline{\Zcal_M^g}=\Zcal_M^g$ and $p_M^g$ is a polynomial in $s$.
For a pointed $M$ put $d=r-1$. All automorphisms in the pointed
construction fix $e$.

\begin{proposition}\label{prop:rec}
There is a unique recursive assignment of a polynomial
$f_M^g(s,x)\in\mathbb C[s,x]$ of total degree at most $d$ for which
\begin{equation}\label{eq:f}
 z_M^g=\sum_{\substack{F\in\LL(M),\ gF=F\\e\notin F}}
    s^{-r(F)} f_{M/F}^g,\qquad
 \overline{z_M^g}=z_M^g,\qquad z_M^g(s,-u)=\Zcal_{M/e}^g .
\end{equation}
Each quotient in the sum retains the image of the mark.
In rank one $f_M^g=1$.
\end{proposition}
\begin{proof}
Write $H$ for the sum over nonempty flats in \eqref{eq:f}. By induction
every monomial $s^a x^b$ of $H$ has $|a|+b\le d$. With subscripts
denoting the sign of the exponent of $s$, set
\[
 R=\overline{H_{<0}}-H_{>0}.
\]
This polynomial has total degree at most $d$, and $H+R$ is symmetric. The discrepancy
\[
               \Zcal_{M/e}^g-(H+R)(s,-u)
\]
is symmetric with exponents between $-d$ and $d$. It equals $q(-u)$
for a unique polynomial $q$ of degree at most $d$, by successively
matching highest powers of $s$. Take $f_M^g=R+q(x)$. The difference of
two solutions is a bar-invariant polynomial in $s,x$, hence independent
of $s$, and vanishes at $x=-u$. This also proves the rank-one assertion.
\end{proof}

\subsection{A linear functional and the product formula}

Define monic polynomials by
\[
 C_{-1}=0,\quad C_0=1,\quad C_{i+1}=xC_i-C_{i-1},\qquad
 U_i=C_i+sC_{i-1}\quad (i\ge0).
\]
Both $(C_i)_{i\ge0}$ and $(U_i)_{i\ge0}$ are bases in $x$ over
$\mathbb C[s,s^{-1}]$. Write
\[
              f_M^g=\sum_{i=0}^d f_{M,i}^g(s)U_i .
\]
Successive elimination of the highest $x$-degree gives
$f_{M,i}^g\in\mathbb C[s]$ of degree at most $d-i$. Set missing
coordinates equal to zero. Let $\ell$ extract the $U_0$ coordinate.

\begin{lemma}\label{lem:ell}
For all $i,j\ge0$ one has $\ell(U_iU_j)=\ind_{i=j}$. Moreover,
$\ell(f_M^g)=p_M^g$.
\end{lemma}
\begin{proof}
Declare the $U_i$ orthonormal for a symmetric bilinear form over
$\mathbb C[s,s^{-1}]$. Since
\[
 xU_0=U_1-sU_0,\qquad xU_i=U_{i+1}+U_{i-1}\quad(i>0),
\]
multiplication by $x$ is self-adjoint. Moving a factor in
$\langle U_iU_j,1\rangle$ proves the first assertion.

The recurrence gives $\ell(C_i)=(-s)^i$ and
\[
 (s-s^{-1})C_i(-u)=(-1)^i(s^{i+1}-s^{-i-1}).
\]
Expanding any bar-invariant $z$ in the $C_i$, with bar-invariant
coefficients, therefore gives
\[
 s\ell(z)-s^{-1}\overline{\ell(z)}=(s-s^{-1})z(s,-u).
\]
For $z=z_M^g$ this says that
\begin{equation}\label{eq:extract}
                     s\ell(z_M^g)+s^{-1}\Zcal_{M/e}^g
\end{equation}
is symmetric. In the expansion of $\Zcal_M^g$ from \eqref{eq:z} the
flats containing $e$ give the second term of \eqref{eq:extract}, by
the rank shift of one. Indeed, writing $J=\cl(\{e\})$, each fixed $F\supseteq J$
corresponds to a fixed flat $F\setminus J$ of $M/e$ with the same
contraction and rank $r(F)-1$. Its normalized weight changes by
$s^1s^{-2}=s^{-1}$. For each nonempty avoiding flat $F$, induction
identifies its term in the first summand with
$s^{1-r(F)}p_{M/F}^g$. Only the empty-flat terms remain to compare.
Both $s\ell(f_M^g)$ and $sp_M^g$ have strictly positive exponents.
Their difference is symmetric, hence zero.
\end{proof}

\begin{proposition}\label{prop:mult}
For $K=A\pc B$ with $g$ preserving both sides and fixing $e$,
\begin{equation}\label{eq:prod}
 f_K^g=f_A^g f_B^g,\qquad
 p_K^g=\sum_{i\ge0}f_{A,i}^g f_{B,i}^g .
\end{equation}
Here the traces on the two sides use the respective restrictions of $g$.
\end{proposition}
\begin{proof}
Since the fixed flats of a stable direct sum form a product,
$Z^g$ also multiplies on such sums. Thus $z_A^g z_B^g$ is symmetric
and evaluates at $x=-u$ to
$\Zcal_{K/e}^g$ by Lemma~\ref{lem:flat} and direct sum multiplicativity.
By the same lemma, fixed avoiding flats correspond to pairs of such
flats. Induction on $r(A)+r(B)$ gives the required term for every
nonempty union in \eqref{eq:f}. Indeed, its contribution is
\[
 s^{-r(F_A)-r(F_B)} f_{A/F_A}^g f_{B/F_B}^g
       =s^{-r(F_A\cup F_B)} f_{K/(F_A\cup F_B)}^g .
\]
When both sides have rank one there are no such terms. The proposed
empty term $f_A^gf_B^g$ has total degree at most $r(K)-1$, so
uniqueness in Proposition~\ref{prop:rec} proves the first formula.
Apply Lemma~\ref{lem:ell} to obtain the second.
\end{proof}

\section{Signed permutations and positivity}\label{sec:sign}

Let $T_m$ consist of $m$ triangles attached at one common element $e$,
with $T_0$ the single element. This is the thagomizer matroid
of the graph $K_{1,1,m}$. Xie, Zhang and Zhong \cite[Theorem~1.1]{XZZ}
compute its equivariant Kazhdan--Lusztig polynomial for the hyperoctahedral
group. We need the pointed polynomial, since we will join $T_m$ to an
arbitrary matroid at $e$ before taking a multiplicity.

Write $W_m=(\mathbb Z/2)^m\rtimes\mathfrak S_m$. Its elements flip the
two new elements of each triangle and permute the triangles. They act by
automorphisms by \eqref{eq:rank}. Let $\epsilon$ be the product of the
flip signs times the sign of the permutation. Denote by $M[e^m]$ the
parallel connection $M\pc T_m$, on which $W_m$ fixes $M$ pointwise.

We use the variable $s$ for the grading as in $p_M^g$. A summand
of degree $j$ in the equivariant polynomial of $M[e^m]$ contributes
to the coefficient of $s^{r(M)+m-1-2j}$.

\begin{theorem}\label{thm:pos}
For a pointed representable matroid $M$ and every $m\ge0$,
\begin{equation}\label{eq:sign}
 f_{M,m}(s)=\frac{1}{|W_m|}\sum_{g\in W_m}\epsilon(g)\,p_{M[e^m]}^g(s).
\end{equation}
In particular the ordinary coordinates $f_{M,m}$ have nonnegative
integer coefficients.
\end{theorem}
\begin{proof}
First suppose the underlying permutation on $k$ triangles consists of
one cycle. Let $\delta\in\{1,-1\}$ be the product of its flip signs
and put $a=1+\delta$. An avoiding flat of a single triangle is empty
or chooses one new element. By Lemma~\ref{lem:flat}, a nonempty fixed
avoiding flat of the cycle chooses one in every pair. The initial choice
propagates around the cycle and returns consistently just when
$\delta=1$. There are thus $a$ such flats, each of rank $k$ with
rank-one quotient. After contracting $e$ the $k$ rank-one summands
are permuted cyclically. The only fixed flats are the two endpoints,
so \eqref{eq:z} forces the trace polynomial $P_{T_k/e}^g$ to be $1$.

Define $D_0=2$, $D_1=x$, $D_{k+1}=xD_k-D_{k-1}$. Then
$D_k(y+y^{-1})=y^k+y^{-k}$. The pointed trace is
\begin{equation}\label{eq:cycle}
 b_{k,\delta}=a s^k+(1-a)(-1)^k D_k(x).
\end{equation}
Indeed, adding the nonempty terms $a s^{-k}$ gives a symmetric
expression with value $s^k+s^{-k}$ at $x=-u$, as required by
\eqref{eq:f}. In particular $f_{\tri}=2s+x=s+U_1$.

For a general signed permutation, the triangles in each cycle form
a stable pointed submatroid. Their parallel connection is $T_m$,
so the cycles contribute multiplicatively by Proposition~\ref{prop:mult}.
Averaging \eqref{eq:cycle} over the flips with the character weight gives
\[
 (-1)^{k-1}\frac{b_{k,+1}-b_{k,-1}}2
                 =(-1)^{k-1}s^k+D_k(x).
\]
Here the two values of $\delta$ are equinumerous, and the factor
$(-1)^{k-1}$ comes from the permutation sign.
The fraction of permutations with cycle counts $(n_k)$ is
$\prod_k(k^{n_k}n_k!)^{-1}$. Expanding the exponential thus gives
\begin{align*}
 \sum_{m\ge0}\frac{v^m}{|W_m|}\sum_{g\in W_m}\epsilon(g)f_{T_m}^g
 &=\exp\left(\sum_{k\ge1}\frac{v^k}{k}
                      \bigl((-1)^{k-1}s^k+D_k(x)\bigr)\right)\\
 &=\frac{1+sv}{1-xv+v^2}
   =\sum_{m\ge0}U_m v^m .
\end{align*}
The second equality follows by taking formal logarithms at
$x=y+y^{-1}$, and the last follows from the recurrence for $C_i$.
Multiply the coefficient of $v^m$ by $f_M$ and apply $\ell$.
By \eqref{eq:prod} and Lemma~\ref{lem:ell} we obtain
\[
 \frac{1}{|W_m|}\sum_{g\in W_m}\epsilon(g)\,p_{M[e^m]}^g
 =\ell(f_M U_m)=f_{M,m}.
\]
In each degree the average is the trace of the idempotent
$|W_m|^{-1}\sum_g\epsilon(g)g$ on a genuine representation.
Its rank is a nonnegative integer.
\end{proof}

For a single triangle, $f_{\tri}=s+U_1$. Thus \eqref{eq:prod}
gives $p_{M[e]}=s p_M+f_{M,1}$. By \eqref{eq:sign} with $m=1$ the
negative eigenspace of the flip contributes exactly $f_{M,1}$.
The positive eigenspace contributes $s p_M$, proving \eqref{eq:flip}.

\section{Deletion and the beta invariant}\label{sec:delete}

Braden and Vysogorets \cite[Theorem~3.2 and Remark~3.3]{BV} give a
parallel-connection formula for graphs and describe a matroid version
under connectivity assumptions on the two deletions. The following
argument uses only that the marks are non-coloops and records the effect
of parallel elements.

\begin{proposition}\label{prop:delete}
Let $K=A\pc B$ for matroids represented over a common field, with neither
mark a coloop. For $L=K\setminus e=A\two B$ one has
\begin{equation}\label{eq:del}
 P_L=P_K+\ind_{\{e\}\in\LL(K)}\,tP_{K/e}.
\end{equation}
In particular $P_L\ge P_K$ coefficientwise.
\end{proposition}
\begin{proof}
If $e$ has a parallel mate, deletion preserves the ranked lattice
and $\{e\}$ is not a flat. Thus the correction in \eqref{eq:del}
vanishes even though our convention makes $K/e$ loopless.
Otherwise use induction on $R=r(K)=r(L)$. Both sides have rank at least
two in this case, so $R\ge3$.

Flats of $K$ map onto flats of $L$ by dropping $e$, with a lift given
by closure in $K$. If $F\in\LL(L)$ spans $e$ in $K$, its unique lift
is $F\cup\{e\}$, with the same rank and the same contraction as in $L$.
Otherwise $F$ itself is a flat of $K$ and the only other possible lift
is $F\cup\{e\}$. This second lift occurs precisely when $e$ has no
parallel mate in $K/F$. By Lemma~\ref{lem:flat}, $K/F$ is a parallel
connection whose marks remain non-coloops. In each quotient the mark
is nonzero and is still spanned by the remaining unmarked elements.

For such an $F\ne\varnothing$ one has $L/F=(K/F)\setminus e$.
If there is just one lift, simplification gives $P_{K/F}=P_{L/F}$.
If there are two, the point of $e$ in $K/F$ is a singleton,
so induction gives
\[
 t^{r(F)}P_{K/F}+t^{r(F)+1}P_{K/(F\cup\{e\})}
                   = t^{r(F)}P_{L/F}.
\]
Thus only the lifts of the empty flat
remain in the difference
\[
                       Z_L-Z_K=P_L-P_K-tP_{K/e}.
\]
Since $K/e=(A/e)\oplus(B/e)$ with both summands of positive rank,
\[
 \deg(tP_{K/e})\le 1+\frac{r(A)-2}{2}+\frac{r(B)-2}{2}<\frac R2 .
\]
The right side of the difference identity has degree strictly below
$R/2$, while the left side is symmetric about $R/2$. Both vanish.
This argument includes $R=3$, for which all smaller gluings used in
the induction have a parallel mate.
\end{proof}

\begin{proposition}\label{prop:beta}
For every pointed representable $M$ of rank $d+1$ one has
$f_{M,d}=\beta(M)$. If $M$ is connected, this number is positive.
\end{proposition}
\begin{proof}
By the total degree bound and monicity,
\[
           w_M=[s^{-d}]f_M(s,-u)=(-1)^d f_{M,d}.
\]
The coefficient of $s^{-d}$ in $\Zcal_{M/e}$ is one. Extracting it
in \eqref{eq:f} gives $\sum_{F:\,e\notin F} w_{M/F}=1$.
Apply this identity to $M/F$ for each avoiding flat $F$. Since
all subflats of an avoiding flat avoid $e$, M\"obius inversion gives
\[
 \sum_{F:\,e\notin F}\mu(F)
 =\sum_{F:\,e\notin F}\mu(F)
      \sum_{\substack{G\ge F\\e\notin G}}w_{M/G}
 =\sum_{G:\,e\notin G}w_{M/G}\sum_{F\le G}\mu(F)
 =w_M .
\]
Group the terms of $\chi_M$ by $H=\cl(F\cup\{e\})$. For every flat
$H$ containing $e$, the sum of the M\"obius weights of all groups
indexed by flats contained in $H$ is $\sum_{F\le H}\mu(F)=0$.
Induction upwards gives zero weight for each group separately.
Only $H$ itself contains $e$ in its group, and all other members have
rank $r(H)-1$. Hence
\[
 \chi_M(t)=(t-1)\sum_{F:\,e\notin F}\mu(F)t^{d-r(F)}.
\]
Differentiating at one proves the identity.

Theorem~\ref{thm:pos} gives nonnegativity. To see strict positivity for
connected $M$, simplify and induct on rank, starting with $\beta=1$ in
rank one. In higher rank take $b$ with connected contraction by
Lemma~\ref{lem:contract}. Simplicity precludes loops after contraction
and connectedness precludes a coloop. The subset expansion
\[
 \chi_M(t)=\sum_{X\subseteq E}(-1)^{|X|}t^{r-r(X)}
\]
follows by grouping by closure and summing the weights below each flat.
Splitting according to membership of $b$ yields
$\chi_M=\chi_{M\setminus b}-\chi_{M/b}$ and therefore
$\beta(M)=\beta(M\setminus b)+\beta(M/b)>0$ by induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:glue}]
Use the ordinary coordinates of Section~\ref{sec:prod}.
Lemma~\ref{lem:ell} and Proposition~\ref{prop:beta} give
\eqref{eq:ends}. Proposition~\ref{prop:mult} gives \eqref{eq:inner},
and Theorem~\ref{thm:pos} proves nonnegativity and the eigenspace
interpretation in \eqref{eq:flip}. Proposition~\ref{prop:delete}
gives \eqref{eq:compare}.
\end{proof}

\subsection{Equal ranks}

At $s=0$ we may keep any one summand in
\eqref{eq:inner}, and the first two coordinates give
\begin{align}
 \oddtop(A\pc B)&\ge f_{A,i}(0) f_{B,i}(0)\qquad (i\ge0),\label{eq:lower}\\
 f_{M,0}(0)&=\oddtop(M),\qquad f_{M,1}(0)=\oddtop(M[e]).\label{eq:first}
\end{align}

\begin{proof}[Proof of Theorem~\ref{thm:equal}]
The connection has rank $2r-1$. Take $i=r-1$ in \eqref{eq:lower}
and use \eqref{eq:ends}. This proves the asserted top
bound, which transfers to the $2$-sum by \eqref{eq:compare}.
For $0\le j<r-1$, contract each side to connected rank $j+1$ while
preserving the mark, using Lemma~\ref{lem:contract}. Each step is a
point contraction of the current parallel connection by
Lemma~\ref{lem:flat}. Apply the top bound just proved in rank $2j+1$,
then \eqref{eq:mono} back along the contractions. Finally
\eqref{eq:compare} transfers positivity in degree $j$ as well.
\end{proof}

\begin{example}
Two triangles give $p_{\tri\pc\tri}=s^2+1$ since $f_\tri=s+U_1$.
The common element is a singleton flat. Its contraction has polynomial
$1$, so the four-element circuit $\tri\two\tri$ has polynomial $1+2t$.
The beta bound is attained for the connection.
\end{example}

\begin{example}\label{ex:fano}
Let $Q$ be the Fano matroid, with any mark. It has seven points
and seven lines, with three points on each line. Thus
$\chi_Q=(t-1)(t-2)(t-4)$ and $\beta(Q)=3$. Comparing the coefficients
of $t^2$ in \eqref{eq:kl} gives $[t]P_Q=7-7=0$, so $P_Q=1$.
Both $f_{Q,0}(0)$ and $f_{Q,1}(0)$ vanish, the latter since $Q[e]$
has even rank. The last coordinate alone survives in \eqref{eq:inner}
at $s=0$, giving
\[
           [t^2]P_{Q\pc Q}=\beta(Q)^2=9.
\]
Since $Q/e$ has rank two, the correction in \eqref{eq:del} is $t$.
Thus the $2$-sum attains the same bound.
\end{example}

\section{Trees of 2-sums}\label{sec:tree}

Suppose the pieces $M_v$ of a tree of $2$-sums are connected and
represented over a common field, with distinct non-coloop marks at
each vertex. The order of gluing is immaterial. One may quotient
the direct sum of all the spans by the differences of marked vectors
for all edges and then delete the marks. At each step the remaining
columns span because neither mark is a coloop. In a tree with an edge,
each initial piece has at least two elements, and a $2$-sum of two such
pieces has size at least that of either. By Lemma~\ref{lem:connected}
the intermediate pieces stay connected, so every unused mark remains
a non-coloop. Write $T$ for the resulting matroid and put
$d_v=r(M_v)-1$. Then $r(T)=1+\sum_v d_v$.

\begin{proposition}\label{prop:tree}
Suppose $r(T)$ is odd. Label each edge by the parity of the sum of the
$d_v$ on either side of its cut. For each vertex $v$, let $S_v$ consist
of the marks at $v$ on edges labeled one. Then $r(M_v)+|S_v|$ is odd
for every $v$, and
\begin{equation}\label{eq:tree}
                 \oddtop(T)\ \ge\ \prod_v \oddtop(M_v[S_v]).
\end{equation}
\end{proposition}
\begin{proof}
The total sum of the $d_v$ is even, so the two choices of side give
the same label. The branches off $v$ partition the other vertices,
giving $|S_v|\equiv d_v\pmod 2$.

Induct on the number of edges, starting with equality at one vertex.
Cut an edge of label $i$, leaving two matroids with the cut marks
retained. Apply \eqref{eq:compare} and \eqref{eq:lower} at index $i$.
By \eqref{eq:first} the resulting lower bound is the product of the
two top coefficients after attaching a triangle at each cut mark
if $i=1$. These attachments may be made in the incident pieces before
gluing, by the quotient description. To see why the procedure iterates, let $X,Y$
be the two vertex sets and put $d(X)=\sum_{v\in X}d_v$, and similarly
for $Y$. The new rank on $X$ is $1+d(X)+i$, which is odd. For any
remaining edge in $X$, take the side of its cut away from the endpoint
of the removed edge. All $d_v$ on that side are unchanged, so the
label persists. The same argument applies to $Y$. The triangle added
when $i=1$ accounts for precisely the cut edge in the list of
attachments at each endpoint. Apply
induction to both trees and multiply the nonnegative bounds.
\end{proof}

In \eqref{eq:tree} each element of a piece is used at most once.
Passing to the simplification can identify several attachment sites.
The next lemma shows that it suffices to keep track of their
multiplicities modulo two.

\begin{lemma}\label{lem:pairs}
Let $N$ be a simplification of a representable $M$ of positive rank. Let
$\pi:E(M)\to E(N)$ take elements to their representatives. For a list
$S$, let $S^*$ be the set of elements of $E(N)$
occurring an odd number of times in $\pi(S)$. Then
\[
  \oddtop(M[S])\ge\oddtop(N[S^*]),\qquad
  r(M)+|S|\equiv r(N)+|S^*|\pmod 2 .
\]
\end{lemma}
\begin{proof}
Rescale parallel columns to equal their representative. Each attachment
at a column $e$ adds $v,v+e$ in a fresh direction $v$. Thus deleting
redundant old copies after attachment gives $N[\pi(S)]$ with all new
pairs still present. The ranked lattice is unchanged.

Omit two occurrences of the same site $e$ and call the remaining
decorated matroid $D$. Restoring the two amounts to connecting $D$
at $e$ to $T_2=\tri\pc\tri$ at its common element. By \eqref{eq:ends}
and \eqref{eq:inner}, $\oddtop(T_2)=1$ since $p_\tri=s$ and
$f_{\tri,1}=\beta(\tri)=1$. Keeping index zero in \eqref{eq:lower}
now gives
\[
      \oddtop(D\pc T_2)\ge\oddtop(D)\oddtop(T_2)=\oddtop(D).
\]
Each omission decreases the rank by two. Iteration proves both claims.
\end{proof}

\begin{lemma}\label{lem:split}
Every connected regular matroid of positive rank is a tree of $2$-sums
of connected regular matroids each of which has at most three elements
or is simple and $3$-connected.
\end{lemma}
\begin{proof}
For a matroid $M$ of size at least four admitting a partition $A,B$
with both sizes at least two and $r(A)+r(B)=r+1$, the two spans meet
in a line. Add a generator of this line as a new mark on each side.
For $X\subseteq A$, the rank including the mark on its side is
\[
 r(X)+1-\dim(\langle X\rangle\cap\langle B\rangle)
                      =1-r(B)+r(X\cup B).
\]
The analogous expression holds on the other side. Thus the two matroids
are independent of the chosen field and regular. Their marks are
non-coloops, and the original matroid is their $2$-sum. A direct summand
on either side disjoint from the mark would split off globally, since
the intersection line lies in the span of the complementary summand.
The two pieces are therefore connected.

Each piece has smaller size. Recurse, keeping all earlier marks on the
sides on which they occur. In a terminal piece of size at least four,
a parallel pair against its complement would give a partition of the
required kind, since connectedness forces the rank sum to exceed $r$.
Hence every such terminal piece is simple and $3$-connected.
\end{proof}

The only simplifications of connected pieces on at most three elements
are a single element and a triangle. We compute their top coefficients
in the next section before completing the reduction.

We first isolate the rank reduction needed when the ranks of the
pieces are bounded. This requires some care because a contraction
at an arbitrary point need not respect the given tree.

\begin{lemma}\label{lem:leaf}
Fix $h\ge1$. Suppose $T$ is a tree of $2$-sums of connected regular
pieces of positive ranks at most $h$, also allowing rank $h+1$ at
vertices of degree at most one. If $r(T)>1$, some point contraction
of $T$ is again a tree satisfying these conditions.
\end{lemma}
\begin{proof}
Absorb a rank-one leaf into its neighbor whenever possible.
This replaces the neighboring mark by one or more parallel copies.
The neighboring piece stays connected and regular of the same rank,
its other marks remain distinct, and its tree degree decreases.
The resulting tree represents the same matroid. Repeat until one
vertex remains or every leaf has rank at least two. In the first case
apply Lemma~\ref{lem:contract}.

Otherwise write $T=A\two B$, where $A$ is a leaf and $B$ is the
remaining tree with the cut mark $e$ retained. By
Lemma~\ref{lem:contract} there is a point $F$ of $A$ avoiding $e$
such that $A/F$ is connected. The image of $e$ is nonzero and still
spanned by the images of the other elements outside $F$, since $e$
was a non-coloop. In particular $A/F$ has at least two elements.
By Lemma~\ref{lem:flat}, $F$ is a point of $A\pc B$ and hence
of $T$. Since $e$ lies outside that point, we have
\[
             T/F=((A/F)\pc B)\setminus e=(A/F)\two B .
\]
This reduces the rank at the leaf by one and preserves the bounds.
\end{proof}

\section{A recurrence for subsets of attachment sites}\label{sec:subsets}

By \eqref{eq:flip}, when a single attachment produces a matroid of
odd rank, the entire top coefficient comes from the negative
eigenspace of the flip. Applying this observation at each site
allows us to compute the top coefficient using only flats of the
original matroid.

Fix a represented matroid $M$ of rank $r$ on $E$. For $F\in\LL(M)$ and
$S\subseteq E\setminus F$, the labels in $S$ remain distinct in $M/F$
even when some become parallel. Let $H_F(S)$ be the multiplicity
polynomial of the product of the flip signs for the group
$(\mathbb Z/2)^S$ acting on the Kazhdan--Lusztig coefficients of
$(M/F)[S]$. Put
\[
 D=r-r(F)+|S|,\qquad
 A_F(S)=\sum_{T\subseteq S} t^{|S|-|T|}H_F(T).
\]

\begin{proposition}\label{prop:subset}
The polynomial
\begin{equation}\label{eq:subset}
     \sum_{\substack{G\ge F\\G\cap S=\varnothing}}
                   t^{r(G)-r(F)}A_G(S)
\end{equation}
is symmetric about $D/2$. Let $B_F(S)$ denote this sum with just the
term $H_F(S)$ removed. For $D>0$ the coefficients of $H_F(S)$ are
zero outside $0\le 2j<D$, and in that range
\begin{equation}\label{eq:compute}
       [t^j]H_F(S)=[t^{D-j}]B_F(S)-[t^j]B_F(S).
\end{equation}
The initial value for $D=0$ is $1$. When $D$ is odd,
\begin{equation}\label{eq:ordinarytop}
             [t^{(D-1)/2}]H_F(S)=\oddtop((M/F)[S]).
\end{equation}
\end{proposition}
\begin{proof}
By the equivariant $Z$-identity \eqref{eq:z}, the sum
of $t^{r(X)}P^g_{(M/F)[S]/X}$ over $g$-fixed flats $X$ is symmetric
about $D/2$. Project to the product of the flip signs.
A flat of the decorated matroid meets the old elements in
$G\setminus F$ for some flat $G\ge F$. For $e\in S\cap G$ the two
new elements must both be in the flat or both outside it. In either
case the flip fixes the flat and acts trivially on the quotient lattice.
Indeed, the pair has disappeared or become parallel. Its trace
therefore equals the dimension in every degree, so the flip acts
trivially on the quotient coefficient spaces. The sign projection thus
annihilates this orbit of flats.

For $G\cap S=\varnothing$ a flat chooses at most one element of each
pair. All such choices are possible. Represent the pair at $e$ by
$v_e,v_e+e$, where the $v_e$ are new independent directions over the
old span. Single choices increase rank by one each without enlarging
the old intersection or forcing their partners. Let $T$ index the
pairs with neither element chosen. For fixed $G,T$ there is one orbit,
with stabilizer the flips on $T$. After contraction each partner of a
chosen element is parallel to its site. Removing these copies gives
$(M/G)[T]$ with the stabilizer action on its lattice. By Frobenius
reciprocity, the multiplicity of the product of flip signs in this induced summand equals the
multiplicity of its restriction to the stabilizer, namely $H_G(T)$.
The rank contribution is $r(G)-r(F)+|S|-|T|$. Summing gives
\eqref{eq:subset}, symmetric by \eqref{eq:z}.

The degree bound and symmetry give \eqref{eq:compute}, and all terms
on its right have come from strictly smaller values of $D$. For odd $D$ and
$S\ne\varnothing$, fix $e\in S$ and set $Q=(M/F)[S\setminus\{e\}]$. In the
normalization $s^{D-1}P_{Q[e]}(s^{-2})$, the top space contributes
to the constant term. By \eqref{eq:flip} the positive eigenspace of
the flip at $e$ contributes $s p_Q$, whose constant term vanishes.
Thus each flip acts by $-1$ on the entire top space, which therefore
affords copies of the product of flip signs.
This proves \eqref{eq:ordinarytop}, including the trivial group
when $S$ is empty.
\end{proof}

\begin{lemma}\label{lem:small}
If $M$ is a single element or a triangle and $S$ is a subset with $r+|S|$ odd,
then $\oddtop(M[S])=1$.
\end{lemma}
\begin{proof}
In rank one the only strict upper flat is the whole flat, which
contributes only for the empty subset. For zero, one or two sites,
formula~\eqref{eq:compute} gives $H$ equal to
$1,0,t$, respectively. This proves the assertion for a single element. For
the triangle $H_{\varnothing}(\varnothing)=1$. Each proper nonempty
flat is a point, and there are $3-|S|$ such flats avoiding $S$.
Substitution gives
\[
\begin{array}{c|ccc}
 |S| &1&2&3\\ \hline
 B_{\varnothing}(S)&t+2t^2&4t^2+t^3&3t^2+4t^3\\
 H_{\varnothing}(S)&t&t&t^2
\end{array}
\]
and the first and last columns give the odd cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
Full support implies non-degeneracy. Every $N[S]$ in the third
assertion is connected and regular by Lemma~\ref{lem:connected} and
\eqref{eq:rank}. Thus non-degeneracy and coefficient nonnegativity
give the third assertion. Conversely, assume the third assertion and
take a connected regular matroid $T$ of odd rank. Use Lemma~\ref{lem:split}
and Proposition~\ref{prop:tree}. Apply Lemma~\ref{lem:pairs}
to each factor \emph{after} taking the bound. Writing $N_v$ for a
simplification, we obtain
\[
 \oddtop(T)\ge\prod_v\oddtop(N_v[S_v^*]),\qquad
 r(N_v)+|S_v^*|\equiv1\pmod2 .
\]
Thus parallel marks can contribute just one site or none, even
though the original edges required distinct marks. The hypothesis covers
the large pieces and Lemma~\ref{lem:small} the small ones. This proves
odd-rank top positivity. Apply \eqref{eq:rankdrop} within the class
of connected regular matroids to obtain full support.
\end{proof}

The small cases already give a family of arbitrarily high rank.

\begin{corollary}\label{cor:sp}
Every matroid obtained from a parallel pair by a sequence of series
and parallel extensions has full support.
\end{corollary}
\begin{proof}
A series extension replaces an element by the two remaining elements
of a triangle in a $2$-sum. Indeed, the new columns $v,v+e$ span $e$,
and the fresh coordinate forces them to occur together in any circuit
meeting them. A parallel extension does the same with
three parallel elements. Each surviving element can be used as a new
mark in the resulting tree. Thus all pieces have rank one or two.
For odd rank use \eqref{eq:tree} and Lemmas~\ref{lem:pairs}
and~\ref{lem:small}. The contractions in Lemma~\ref{lem:leaf}
with $h=2$ keep every piece of rank at most two, so \eqref{eq:mono}
gives the other coefficients.
\end{proof}

\section{Finite verification and the rank bounds}\label{sec:finite}

\begin{lemma}[Computer-assisted]\label{lem:finite}
Let $M$ be simple and connected of positive rank $r$, representable
over both $\F_2$ and $\F_3$. Then $\oddtop(M[S])>0$ for every
$S\subseteq E(M)$ with $r+|S|$ odd if $r\le6$, and for
$S=\varnothing$ if $r=7$.
\end{lemma}

\begin{proof}
Fix $r$ and start both representations with the identity basis.
The support of each further column is determined by the basis elements
it can replace. Thus both supports coincide. Simplicity requires
distinct nonzero binary columns. For each unused support consider all
ternary columns $v$ on it with first nonzero entry one.

\emph{Extension test.}
Assume the old rank functions agree. Run through ternary normals
$y$ with first nonzero entry one. Whenever the old columns annihilated
by $y$ have binary rank $r-1$, require
\begin{equation}\label{eq:hyper}
 y\cdot v=0\text{ in }\F_3
 \quad\Longleftrightarrow\quad
 |\supp(y)\cap\supp(v)|\equiv0\pmod 2 .
\end{equation}
These kernels give precisely the old hyperplanes. In fact a zero set of rank $r-1$ spans
the entire kernel of $y$, and every hyperplane arises in this way.
The corresponding binary normal has the same support as $y$, by
testing basis columns.
Hence the tests are necessary. They suffice because whenever a new
column lies outside an old span, one can extend a basis of that span by
the column and complete to a basis with old columns. Omitting the new
column gives a separating old hyperplane. This determines membership
in every old span and hence every new rank.

\emph{Choice of signs.}
Two ternary realizations of one binary configuration in this basis
differ by row and column signs. Label each nonzero entry outside the
basis by the ratio of the two realizations there, viewed as an edge
between its row and column. A chordless cycle gives a square minor
with just two determinant terms. It vanishes in characteristic two,
hence in both realizations by basis replacement. Dividing the two
cancellation identities shows that the alternating products of ratios
agree. Thus the product around the cycle is one. Splitting along
chords gives this for all cycles since each ratio squares to one.
Path products from roots of a spanning forest now give vertex signs
whose products realize the ratios. Compensate row signs on the basis
by column signs.

\emph{Coverage.}
Keep the first successful signing per support and merge equal-size
configurations only by invertible binary linear maps carrying one
column set onto the other. To transport an extension across a merger, relabel the
old ternary columns and normalize on the retained basis. The row signs
just proved to exist carry the new column along, up to scaling.
Order any target configuration with its basis first.
Inductively an isomorphic copy of each spanning prefix survives,
since every admissible next column can be transported to the retained
representative and its signing can be normalized. We keep disconnected
prefixes and stop at the first empty layer.
The last nonempty sizes for $r=1,\ldots,7$ are respectively
$1,3,6,10,15,21,28$.

\emph{Testing.}
For each connected representative generate all flats by adjoining one
column and closing, starting at $\varnothing$. Every cover arises this
way. Use Proposition~\ref{prop:subset} to evaluate \eqref{eq:compute}
in order of decreasing flat rank, taking proper subsets before their
supersets within each flat. In rank seven only the empty subset is
needed throughout. In smaller ranks use every disjoint subset.
An isomorphism carries subsets bijectively and extends to their attached
pairs. At the empty flat we check \eqref{eq:ordinarytop} for strict
positivity on each labeled subset of permitted size $k$, verifying the
count $\binom nk$ for each connected representative of size $n$. The minima in
Table~\ref{tab:tests} prove the lemma. Appendix~\ref{app:implementation}
gives the algorithms and arithmetic checks.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Enumeration by original rank. Tests count labeled subsets of
connected representatives with odd decorated rank. In rank seven
only the empty subset is tested. The last two columns give the
minimum and sum of the resulting top coefficients.}
\label{tab:tests}
\smallskip
\begin{tabular}{r r r r r r}
\hline
$r$ & All classes & Connected & Tests & Minimum & Sum\\
\hline
1 & 1 & 1 & 1 & 1 & 1\\
2 & 2 & 1 & 4 & 1 & 4\\
3 & 5 & 3 & 56 & 1 & 202\\
4 & 17 & 11 & 1\,552 & 1 & 54\,053\\
5 & 81 & 61 & 69\,600 & 1 & 45\,338\,598\\
6 & 634 & 535 & 6\,326\,592 & 2 & 168\,332\,472\,825\\
7 & 9\,079 & 8\,348 & 8\,348 & 2 & 579\,981\\
\hline
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:reg}]
Regularity supplies both representations. For a single matroid of rank
$r\le8$ and any $0\le 2j<r$, use Lemma~\ref{lem:contract} to reach
connected rank $2j+1\le7$. Simplify and apply the empty-subset test
of Lemma~\ref{lem:finite}, then use \eqref{eq:rankdrop}.
In particular, degree three in rank eight follows from the rank-seven
test after one connected contraction.

For an odd-rank tree apply Proposition~\ref{prop:tree} and
Lemma~\ref{lem:pairs}. Through rank six the subset tests cover every
resulting factor, regardless of vertex degree. At a rank-seven vertex,
$|S_v|\equiv 7-1\equiv0\pmod2$ and $|S_v|\le1$. Thus
$S_v=\varnothing$, so the rank-seven computation suffices.

For an arbitrary tree in the statement, apply Lemma~\ref{lem:leaf}
with $h=6$ repeatedly until the rank is $2j+1$. The odd-rank result
just proved and \eqref{eq:mono} give positivity in degree $j$.
\end{proof}

\section{Discussion and open problems}\label{sec:open}

The unrestricted conjecture of Gedeon, Proudfoot and Young remains
open. The Fano example illustrates the role of regularity. More
generally, Vecchi \cite[Theorem~4.4]{V} showed that a connected
modular matroid of rank at least three cannot be regular. In a
different direction, Ferroni, Nasr and Vecchi
\cite[Proposition~4.8]{FNV} showed that a regular matroid admitting
a free subset in their sense is graphic and arises from a cycle by
adding parallel copies of a single edge. Corollary~\ref{cor:sp}
applies to this family, since a cycle is obtained from a parallel
pair by series extensions.

Theorem~\ref{thm:reduction} and Lemma~\ref{lem:finite} leave a specific
family of odd top coefficients to determine. For a simple $3$-connected
regular matroid $N$ of rank seven, the remaining subsets have positive
even size. In higher ranks one needs all subsets for which $r(N)+|S|$
is odd. The verification in rank seven covers the empty subset.

The scalar product \eqref{eq:prod} explains a difficulty with extending
the equal-rank argument. At the identity the last coordinate on each side is positive
for connected inputs, but the indices of these coordinates differ
when the ranks differ. In particular, a single triangle tests index
one at $s=0$, irrespective of the rank on the other side. For the
remaining family, \eqref{eq:ordinarytop} expresses the question as
nonvanishing of a specific sign multiplicity. A proof of this
nonvanishing for all the indicated $N,S$ would settle the conjecture.

\appendix
\section{Reproducing the finite computation}\label{app:implementation}

The accompanying directory \texttt{verify} contains the enumeration,
the coefficient calculation and a reference implementation. The full
calculation uses Python 3.10 or later and GNU \texttt{g++} with C++20
support. Run the following command from the directory containing
\texttt{verify}, with assertions enabled.
\begin{verbatim}
python verify/check_main.py --full
\end{verbatim}
The driver builds \texttt{enumerate.cpp} and \texttt{decorate.cpp}.
The transcript \texttt{full\_run.txt} includes the number of classes at
each size and separate totals by number of attachments. The run uses no
matroid or polynomial library. Table~\ref{tab:six} gives the counts
by number of sites for the largest decorated calculation.

\begin{table}[htbp]
\centering
\caption{Rank six, with $k$ distinct attachment sites.}\label{tab:six}
\smallskip
\begin{tabular}{r r r r}
\hline
$k$ & Subsets tested & Minimum & Sum of top coefficients\\
\hline
1 & 6\,788 & 2 & 237\,095\\
3 & 153\,992 & 4 & 19\,679\,476\\
5 & 839\,449 & 8 & 413\,612\,617\\
7 & 1\,780\,964 & 19 & 3\,622\,023\,720\\
9 & 1\,882\,514 & 65 & 16\,409\,203\,229\\
11 & 1\,151\,719 & 238 & 41\,149\,359\,655\\
13 & 420\,021 & 3\,435 & 55\,928\,687\,922\\
15 & 83\,345 & 36\,896 & 38\,207\,156\,045\\
17 & 7\,567 & 256\,211 & 11\,433\,219\,027\\
19 & 232 & 2\,707\,131 & 1\,133\,756\,570\\
21 & 1 & 15\,537\,469 & 15\,537\,469\\
\hline
\end{tabular}
\end{table}

\subsection{Extension and isomorphism}

A binary vector is encoded by its support mask, with bit zero first.
Binary addition is exclusive or. For a nonzero mask $x$ the negative
entries of a normalized ternary vector range over the submasks of $x$
missing its least significant set bit. This gives $(3^r-1)/2$ vectors,
at most $1093$. For each normal the program stores two bit sets, one
for orthogonality and one for the equivalence in \eqref{eq:hyper}.
The routine \texttt{extensions} constructs the old column set
annihilated by each normal. It skips sets of size less than $r-1$ and
uses binary elimination to test the rank of the others. Intersecting
the allowed sets for rank $r-1$ gives all admissible columns.
It then skips used supports and further successful signings of the
same support, as justified by the signing argument in Section~\ref{sec:finite}.

To compare configurations, choose a domain basis one column at a time
outside the span already constructed. Starting with the list $(0)$,
append at each step the translate of the list by the new column.
The array then lists all vectors in basis order. The routine
\texttt{match} tries the same construction for the images of the basis
vectors, using columns outside the image span. At a doubling step
it compares colors throughout the new coset. The low bit of each color
is membership in the configuration, and a successful comparison checks
membership again on the two full arrays. Thus each merger gives an
invertible linear map of column sets.

For completeness, the filters used to restrict this search also preserve
every isomorphism. If $a$ is the membership function on $\F_2^r$, the
sum and difference steps of \texttt{transform} compute
\[
             (Wa)(y)=\sum_x(-1)^{x\cdot y}a(x)\pmod {2^{64}},
\]
as each step sums over one additional bit. Under an invertible linear
map $T$ of the columns, $a$ becomes $a\circ T^{-1}$ and $Wa$ becomes
$(Wa)\circ T^{\mathsf t}$. Applying a fixed scalar function entrywise
commutes with this permutation. A second transform therefore permutes
the resulting values by $T^{-1}$, just as for $a$. Recording membership
in the low bit preserves this property, and the sum of a fixed function
of the values over the columns is an invariant bucket key. The images
under an isomorphism of any chosen domain basis are among the tried
branches. Collisions of keys or colors can only require additional
comparisons. Together with the fact that a binary matroid isomorphism
is linear (the images of a basis determine every other support by
basis exchange), this proves the class counts in
Table~\ref{tab:tests} use one representative per isomorphism class.

For connectivity, start with the first basis bit and repeatedly adjoin
all supports meeting the current bits. At most $r$ passes suffice to
obtain the basis part of the corresponding graph component. The
driver independently checks that every nontrivial basis partition
with the first bit on its designated side is crossed by some support
exactly when the program reports connectedness. It also checks the
layer counts against the rows received.

\subsection{Flat and subset tables}

For a flat $F$, reduce every outside column modulo a binary echelon
basis of the span of $F$. Group equal reduced columns, obtaining parallel
classes of sizes $m_1,\ldots,m_q$ in $M/F$. Adjoining one full class
to $F$ gives a cover. Iterating this operation in increasing rank and
suppressing duplicates constructs the entire lattice. Process the
resulting flats in reverse order.

Below rank seven store one entry for each vector
$\mathbf u=(u_1,\ldots,u_q)$ with $0\le u_i\le m_i$, where $u_i$
counts the sites selected in class $i$. Permutations of a parallel
class preserve the matroid and transport the flip character. Thus the
values of $H_F$ and $A_F$ depend only on these counts. In this notation
\begin{equation}\label{eq:binom}
 A_F(\mathbf u)=\sum_{\mathbf v\le\mathbf u}
      \left(\prod_i\binom{u_i}{v_i}\right)
      t^{|\mathbf u|-|\mathbf v|}H_F(\mathbf v),
 \qquad |\mathbf u|=\sum_i u_i .
\end{equation}
At $F=\varnothing$ all classes are singletons by simplicity. In rank
seven the table at every flat has just the entry for no sites.

The routine \texttt{transfer} accumulates the terms of
\eqref{eq:subset} from $G>F$. Each class at $F$ is either contained in
$G$ or maps wholly into a class at $G$. In the first case its count
must vanish. In the second, counts mapping to the same class are added.
The resulting vector indexes $A_G$, which is shifted by $r(G)-r(F)$.
There is no binomial factor in this step because the selected subset
is fixed. The table index is the sum of each count times the product
of the digit ranges $1+m_i$ at less significant positions. Counts
merged at $G$ fit their ranges since the original classes are disjoint.

It remains to add the $G=F$ terms with $\mathbf v<\mathbf u$ in
\eqref{eq:binom} and evaluate \eqref{eq:compute}. The routine
\texttt{solve} traverses the digits from most to least significant, in
increasing order of their values. The following invariant allows a
single array to hold first $H_F$ and then $A_F$. Upon completion of
a fixed prefix, its entire slice has been transformed by
\eqref{eq:binom} on the suffix digits alone.

Indeed, partition the proper subchoices by the first digit where they
differ from $\mathbf u$. Earlier digits agree. At that digit, say $u$,
take $v<u$. The slice for $v$ is complete on the suffix by the invariant.
Read it at the same suffix index and multiply by
$\binom uv t^{u-v}$. Summing these contributions and the strict upper
flat terms gives exactly $B_F(S)$, so at the leaf of the traversal
one stores \eqref{eq:compute}, or $1$ in rank zero with no sites.
This proves the invariant for an empty suffix. After all values of a
digit have been processed, add the same weighted lower slices to each
target slice in \emph{decreasing} target order. The lower slices are
then still unchanged in that digit. This proves the invariant by
induction on suffix length and leaves the full array $A_F$ for use
at lower flats. The odd top tests are performed at the leaves before
these transformations.

\subsection{Arithmetic and checks}

The maximum numbers of columns found in ranks one through seven were
$1,3,6,10,15,21,28$. Enumeration asserts $n<63$ for its column masks.
The coefficient program requires $n<31$ and either rank seven with
no sites or $n+r<28$. Since $\prod_i(1+m_i)\le2^n$, all masks and
table indices fit in signed 32-bit integers. For a digit of stride
$a$, replacing $u$ by $v<u$ moves back $(u-v)a$ entries. The path
to a leaf records one such displacement for each smaller value of
each digit, exactly $|\mathbf u|$ entries, within the 32 allocated slots.

The degree of $A_G(S)$ is at most $r-r(G)+|S|$, so the shifted degree
in \eqref{eq:subset} is at most $D$. A shift by $u-v$ in the digit
calculation respects the same bound after increasing that digit to $u$.
For a whole slice the suffix size is bounded by the sum of its class
sizes. Thus degrees never exceed $27$, within the 28 coefficient slots.
All coefficient arrays start at zero. The program checks unsigned
64-bit addition and multiplication for overflow in the polynomial
calculation, binomial coefficients, test counts and top sums. It checks
the order of the operands before the subtraction in \eqref{eq:compute}.
The modular arithmetic used for isomorphism filters is confined to the
enumeration.

For every row and size $k$ the program checks the number of top tests
against $\binom nk$ for a connected row of allowed parity and size,
and zero otherwise. The Python driver computes the counts independently
by size with arbitrary-precision integers and checks the seven summaries.
The following commands give additional checks.
\begin{verbatim}
python verify/reference.py 1 2 3 4
python verify/check_main.py
python verify/audit_a_check.py
\end{verbatim}
The first program enumerates with an ordered unit basis and uses the
literal subset sum in \eqref{eq:subset}. It reproduces the first four
rows. The second uses M\"obius inversion on every interval and checks
\eqref{eq:kl} directly for the 61 odd cases through rank three.
The full run also checks the undecorated connected inputs through rank
five by this recursion. The last program checks 70 pairs of inputs over
two fields, signed permutation multiplicities on 15 pointed matroids
and four tree bounds. An additional calculation with ordinary graphic
flats in that program gives $15\,537\,469$ for the top coefficient
of the cycle matroid of $K_7$ with a triangle on each of its 21 edges.
These independent calculations cover selected cases of the full
enumeration.

\subsection{Executable reference calculation}

For a self-contained specification we include the Python calculation
of \texttt{reference.py}. Its arguments are the ranks to enumerate.
It prints the columns of Table~\ref{tab:tests} in order. The uncompressed
subset loops are practical for the first four rows. The larger rows
in the table were obtained with the optimized calculation above.

The variable \texttt{V} lists normalized ternary vectors, \texttt{b}
their binary supports and \texttt{Z} their orthogonal sets. In
\texttt{iso}, the list \texttt{U} contains the images of the first
$2^j$ masks after choosing images for $j$ unit vectors. Each extension
checks membership throughout the next coset. The grouping key counts,
for each column $a$, columns $c$ with $a+c$ in the configuration.
Its sorted values are invariant under linear maps. The final connectivity
test checks every proper basis part containing bit zero.
\begingroup
\footnotesize
\begin{verbatim}
from itertools import product
from functools import cache
import sys

def span(B):
    U={0}
    for x in B:
        U|={x^y for y in U}
    return U

def rows(r):
    I=tuple(1<<i for i in range(r))
    V=[v for v in product((0,1,-1),repeat=r) if next(filter(bool,v),0)==1]
    b={v:sum(i for i,a in zip(I,v) if a) for v in V}
    Z={v:{w for w in V if sum(i*j for i,j in zip(v,w))%3==0} for v in V}
    def iso(A,B,U=[0]):
        if len(U)==1<<r:
            return True
        return any(iso(A,B,U+[x^y for y in U]) for x in B if x not in U
                   and all((len(U)+i in A)==(x^y in B)
                           for i,y in enumerate(U)))
    L=[tuple(v for v in V if b[v] in I)]
    while L:
        D={}
        for C in L:
            A={b[v] for v in C}
            yield A
            H=[y for y in V
               if len(span(b[v] for v in C if v in Z[y]))==1<<(r-1)]
            seen=A.copy()
            for v in V:
                x=b[v]
                if x in seen or any((v in Z[y])!=((x&b[y]).bit_count()%2==0)
                                    for y in H):
                    continue
                seen.add(x)
                B=A|{x}
                key=tuple(sorted(sum((a^c) in B for c in B) for a in B))
                group=D.setdefault(key,[])
                if not any(iso(B,Q) for Q,T in group):
                    group.append((B,C+(v,)))
        L=[T for group in D.values() for Q,T in group]

def subsets(A):
    for bits in product((0,1),repeat=len(A)):
        yield frozenset(x for x,k in zip(A,bits) if k)

def tests(E,r):
    R={frozenset():0}
    L=list(R)
    for F in L:
        for x in E-F:
            G=frozenset(E&span(F|{x}))
            if G not in R:
                R[G]=R[F]+1
                L.append(G)
    @cache
    def H(F,S):
        d=r-R[F]+len(S)
        if not d:
            return [1]
        z=[0]*(d+1)
        for G in L:
            if F<=G and not G&S:
                for T in subsets(S):
                    if G!=F or S!=T:
                        for i,c in enumerate(H(G,T)):
                            z[R[G]-R[F]+len(S)-len(T)+i]+=c
        return [z[d-i]-z[i] for i in range((d+1)//2)]
    for S in subsets(E if r<7 else set()):
        if (r+len(S))%2:
            a=H(L[0],S)[-1]
            assert a>0
            yield a
    H.cache_clear()

for arg in sys.argv[1:]:
    r=int(arg)
    n=m=0
    a=[]
    for E in rows(r):
        n+=1
        if all(any(x&p and x&~p for x in E) for p in range(1,(1<<r)-1,2)):
            m+=1
            a.extend(tests(E,r))
    print(r,n,m,len(a),min(a),sum(a),flush=True)
\end{verbatim}
\endgroup

\bibliographystyle{plain}
\bibliography{refs}
\end{document}